%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{tikz,xcolor}
\usetikzlibrary{positioning,arrows.meta}
\definecolor{ink}{HTML}{153F53}
\definecolor{sea}{HTML}{006D70}
\definecolor{rust}{HTML}{AC4922}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea]{hyperref}
\usepackage{bookmark}
\usepackage{needspace}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\hypersetup{pdftitle={Where to Break Paths to Minimize the Spectral Gap},pdfauthor={Saman Farhat}}
\newcommand{\calF}{\mathcal F}
\newcommand{\gap}{\lambda_*}
\newcommand{\V}{\mathcal V}
\newcommand{\E}{\mathcal E}
\newcommand{\one}{\mathbf 1}
\newcommand{\R}{\mathbb R}
\newcommand{\spread}{\operatorname{spread}}

\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Where to Break Paths to Minimize the Spectral Gap}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={Where to Break Paths to Minimize the Spectral Gap},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{Where to Break Paths to Minimize the Spectral Gap}{Saman Farhat}

\begin{abstract}
Start with an unweighted tree and join pairs of its vertices by
paths. Give each path at least two new internal vertices of its
own and delete one edge between them. We minimize the
resulting tree's spectral gap, its second smallest Laplacian
eigenvalue. For every fixed $\varepsilon>0$ our deterministic
polynomial-time algorithm finds a tree whose gap is at most
$2+\varepsilon$ times a computed lower bound on the minimum.

For added paths of four edges, deciding whether the minimum is at
most a given positive rational threshold is NP-complete even when
every resulting tree has diameter six. At diameter eight this holds
even for pairwise vertex-disjoint paths. With unrestricted diameter,
even this disjoint case admits no polynomial-time approximation
scheme for finding a tree unless $\mathrm P=\mathrm{NP}$.

For small averaging steps the minimum gap determines the slowest
convergence. Transfers rounded to the nearest grid point with ties
towards zero eventually stop. For periodic schedules with sufficient
input range, the edges used infinitely often determine the worst
final root-mean-square error. Switching can reduce this error by a factor
linear in the number of vertices even at maximum degree five.
\end{abstract}

\section{Where should a path be broken?}\label{sec:intro}

Join the ends of an edge $ab$ by a path $a,x,y,z,b$. We want
a tree again, and we want to keep $ab$, $ax$ and $zb$. The only
choice is which side keeps $y$. Cutting $xy$ leaves $y$ on the
side of $b$, and cutting $yz$ leaves it on the side of $a$.
Either way we get a path on five vertices (Figure~\ref{fig:split}).
Suppose each vertex holds a number and neighbours repeatedly
exchange a small fraction of their difference. The two trees differ
only in their labelling, so the worst rate of convergence to the
mean is the same.

Now put a second path of four edges between $a$ and $b$, with
three new internal vertices of its own. Breaking each path leaves
two pieces, or branches, of lengths one and two. Should we put the two
longer branches at the same end of $ab$ or at opposite ends?
The sorted degrees are the same. Yet averaging can be
slower when the longer branches are at opposite ends. Which side
should keep $y$ now depends on where we break the second path.
We give the calculation at the end of Section~\ref{sec:core}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
 v/.style={circle,draw=ink,inner sep=1.8pt,fill=white,minimum size=5mm}]
\foreach \s/\j in {0/1,6.4/2}{
 \begin{scope}[xshift=\s cm]
 \foreach \nam/\xx/\yy in {a/0/0,b/4/0,x/.65/1.05,y/2/1.05,z/3.35/1.05}
   \node[v] (\nam) at (\xx,\yy) {$\nam$};
 \draw[ink,very thick] (a)--(b);
 \draw[sea,very thick] (a)--(x) (b)--(z);
 \ifnum\j=1
   \draw[sea,very thick] (y)--(z);
   \draw[rust,dashed,thick] (x)--(y);
   \node[ink] at (2,-.49) {Split $(1,2)$};
 \else
   \draw[sea,very thick] (x)--(y);
   \draw[rust,dashed,thick] (y)--(z);
   \node[ink] at (2,-.49) {Split $(2,1)$};
 \fi
 \end{scope}}
\end{tikzpicture}
\caption{Two ways to break the path $a,x,y,z,b$ while keeping
the original edge $ab$. The dashed edge is removed. The ordered pair gives the
branch lengths at $a$ and $b$. Each tree is a path on five vertices.
Their union is the five-cycle.}
\label{fig:split}
\end{figure}

\subsection{Feasible trees and the spectral gap}

Let $H$ be a tree on $h_0\ge2$ vertices. We call $H$ the
\emph{core}. For each $j=1,\ldots,J$, with $J\ge1$, join distinct
core vertices $a_j,b_j$ by a path with $s_j\ge2$ internal vertices.
The internal vertices are new and belong to no other path.
The paths may share an endpoint or even both endpoints. All edges
have weight one. The input lists the vertices and edges explicitly,
so the total number of vertices is $n=h_0+\sum_j s_j$.

We \emph{break} each added path by deleting one interior edge,
that is, an edge between internal vertices. The two remaining pieces are \emph{branches}, one at each
endpoint. We count edges to measure length. A \emph{split}
$(r_j,s_j-r_j)$ specifies the lengths at $a_j$ and $b_j$,
respectively, where $1\le r_j\le s_j-1$. For example, deleting
$xy$ in Figure~\ref{fig:split} gives the split $(1,2)$.

Each branch meets the core at just one vertex, so the resulting
graph is a tree. Write $\calF$
for the family of these \emph{feasible trees}. It has
$\prod_j(s_j-1)$ members. To change one split, restore the missing
edge and remove another interior edge of the same path.

Each added path increases the degree of each of its two endpoints
by one, wherever we put the break. Of the $s_j$ internal vertices on
path $j$, two become leaves and the other $s_j-2$ have degree two.
Thus the sorted degree sequence is the same throughout $\calF$,
although the leaves can change.

For a connected graph $G$ the \emph{Laplacian} $L_G$ has the degrees
on the diagonal, $-1$ at adjacent pairs and zero elsewhere. For a
real vector $z$ on its vertices, write $\E_G(z)$ for the energy
along edges and $\V_G(z)$ for the sum of squared deviations from
the mean. Thus
\[
 \E_G(z)=\sum_{vw\in E(G)}(z_v-z_w)^2,\qquad
 \V_G(z)=\min_{c\in\R}\sum_{v\in V(G)}(z_v-c)^2 .
\]
The minimizing $c$ is the mean. We use $\|z\|$ for the Euclidean
norm. The second smallest eigenvalue of $L_G$ is the \emph{spectral gap}
or \emph{algebraic connectivity} of $G$. Denote it by $\lambda(G)$.
We have $\E_G(z)=z^{\mathsf T}L_Gz$, and the kernel consists of
constant vectors. Subtracting the mean therefore gives
\[
 \lambda(G)=\min_{z\ \mathrm{nonconstant}}\frac{\E_G(z)}{\V_G(z)} .
\]
We seek a feasible tree attaining $\gap=\min_{T\in\calF}\lambda(T)$.

\paragraph{Why minimize the gap?}
In one averaging step, each vertex sends to each neighbour a
fraction $\gamma$ of the difference between their values. A
negative transfer means that the vertex receives that amount in
absolute value. On a tree $T$ the simultaneous update has matrix
$I-\gamma L_T$. The mean is preserved, so it suffices to follow
the vector of deviations from the mean.

Let $\Delta$ bound the degrees in all feasible trees and take
$0<\gamma\le1/(2\Delta)$. Summing
$(z_v-z_w)^2\le2z_v^2+2z_w^2$ over edges gives
$\E_T(z)\le2\Delta\|z\|^2$. The update matrix therefore has
nonnegative eigenvalues. On mean-zero vectors its Euclidean
operator norm, the largest ratio of the new norm to the old one,
is $1-\gamma\lambda(T)$.

Even if we choose a different tree at every step, after $t$ steps
the norm of the deviation is at most $(1-\gamma\gap)^t$ times its
initial value. Equality is possible for every $t$ at once. Keep
one minimizing tree and start with an eigenvector for its gap.
So a single tree suffices to attain the slowest rate, even when
we are free to switch trees at every step.

\subsection{Related work}

What can the common features of the feasible trees tell us about
the minimum? The \emph{diameter} of a tree is the largest distance
between two vertices. Fallat and Kirkland~\cite[Theorem~3.2]{fallat}
determine the minimum algebraic connectivity over all trees with
a given number of vertices and a given diameter. For a prescribed
degree sequence, B{\i}y{\i}ko\u{g}lu and
Leydold~\cite[Theorem~1]{degrees} show that every minimizing tree
is a \emph{caterpillar}, a tree whose non-leaf vertices form
a path. The core alone can rule out every caterpillar. In both
constructions of Theorem~\ref{th:hard}, one vertex still has at
least three neighbours after the leaves are removed.

There is also a natural local rule to try. For two paths of
lengths $k,l$ attached at a common vertex of a tree on at least
two vertices, where $1\le k\le l$, Patra and
Lal~\cite[Theorem~2.4]{patra} show that changing the lengths
to $k-1,l+1$ cannot increase the gap. Our two branches have
distinct attachment vertices. In Example~\ref{ex:interior} the
middle split $(2,2)$ gives a strictly smaller gap than either
$(1,3)$ or $(3,1)$.

How hard is it to choose the edges to remove? Recall that $\mathrm P$ consists of decision problems solvable in
polynomial time and $\mathrm{NP}$ of those whose yes answers admit
polynomial-length certificates verifiable in polynomial time. A
problem is NP-hard if every problem in $\mathrm{NP}$ reduces to it
in polynomial time, and NP-complete if it also belongs to $\mathrm{NP}$.

Mosk-Aoyama~\cite{mosk} proves that adding a prescribed number
of edges to maximize algebraic connectivity is NP-hard. Sun, Zhang
and Ruan~\cite{sun} consider deleting edges to
reduce algebraic connectivity in community detection. Here we
must delete one interior edge from each path, and every allowed
set of deletions leaves a tree. The same family arises when
moving blockers temporarily prevent the use of certain edges
\cite{protected}. Appendix~\ref{sec:motion} explains when the
breaks can still be changed one at a time.

\subsection{Results}

\paragraph{How much do the restrictions help?}
Suppose every added path has four edges, so each break assigns
just one middle vertex. Given a positive rational threshold $t$,
deciding whether $\gap\le t$ is NP-complete under either of the
following separate restrictions (Theorem~\ref{th:hard}).
\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
Restriction on added paths & Diameter of every feasible tree\\
\midrule
Distinct unordered pairs of endpoints & 6\\
Pairwise vertex-disjoint paths & 8\\
\bottomrule
\end{tabular}
\end{center}
Thus the number of vertices, diameter and degree sequence can all
be fixed within an instance. To test a threshold, subtract it
from the diagonal of the Laplacian and eliminate vertices by
completing squares. Our construction reduces the test to a matrix
on two vertices, for every choice of breaks. Gernandt and Pade~\cite{pade}
use a related elimination to study eigenvectors of tree Laplacians.
Here one more elimination tells us which side of the threshold
the gap lies on.

\paragraph{Finding a tree and a lower bound.}
For each fixed $\varepsilon>0$, Theorem~\ref{th:approx} gives a
deterministic polynomial-time algorithm returning a feasible
tree $T$ and a number $b$ with
\[
                  b\le\gap\le\lambda(T)\le(2+\varepsilon)b .
\]
To get the lower bound we allow the two ends of a path to keep
more internal vertices between them than the path contains.
Extending a branch cannot increase the gap.
When we remove the excess, we choose the vertices to keep by
tracking how much of a test vector's variation survives.

Could we replace $2+\varepsilon$ by $1+\varepsilon$ for every fixed
$\varepsilon>0$? Unless $\mathrm P=\mathrm{NP}$, this is impossible
even for pairwise vertex-disjoint paths of four edges
(Theorem~\ref{th:noptas}). That construction has growing diameter.
This leaves open the approximation question at fixed diameter.

\paragraph{When transfers are rounded.}
If the amount sent on each edge is rounded to a fixed grid,
the lower bound $b$ still controls the error at a given time
(Theorem~\ref{th:round}). Eventually all transfers stop. In
Figure~\ref{fig:split} the two trees have identical gaps, yet
alternating them requires the final values to give zero transfer
on all five edges of the cycle. In general the edges used infinitely
often bound the remaining error (Theorem~\ref{th:stationary}).
At maximum degree five, switching can reduce the worst final
root-mean-square deviation from the mean by a factor of order $n$
(Corollary~\ref{cor:expander}). Section~\ref{sec:average} gives
the rounding rule and compares it with earlier averaging models.

We begin with a simpler estimate of $\gap$ that requires only one
weighted eigenvalue of the core and the longest possible branch.
It gives a factor of six and shows how these two parts of the tree
enter the calculation (Theorem~\ref{th:core}).

\input{core}
\input{approximation}
\input{hardness}
\input{averaging}
\clearpage
\appendix
\input{switches}

\needspace{7\baselineskip}
\small
\let\originalbibliography\thebibliography
\renewcommand{\thebibliography}[1]{\originalbibliography{#1}%
  \setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}}
\bibliographystyle{plain}
\bibliography{references}
\end{document}

%% file: core.tex
\section{A bound from one weighted core}\label{sec:core}

A vector of small energy can still have widely separated values.
It can change a little at each step along a long branch. Or it can
take different values on two parts of the core and repeat those
values on many branch vertices. We bound these two effects separately, using the same
bounds for every choice of breaks.

Call the core vertex where a branch begins the \emph{anchor} of
each vertex on that branch. A core vertex anchors itself. Let
$w_i(T)$ be the number of vertices with anchor $i$ in $T$. If we
extend a vector $y$ on the core by giving each branch vertex the
value at its anchor, the extension has energy $\E_H(y)$. In the
sum of squared deviations, however, $y_i$ occurs $w_i(T)$ times.

To choose one set of weights, split each path as evenly as possible.
When $s_j$ is odd, give the extra vertex to either endpoint.
Write $T_0$ for this \emph{balanced tree} and $w_i^*=w_i(T_0)$.
Its weighted core gap is
\[
 \rho=\min_{y\ \mathrm{nonconstant}}
 \frac{\E_H(y)}{\min_b\sum_i w_i^*(y_i-b)^2}.
\]
In fact, with $W=\operatorname{diag}(w_i^*)$, $\rho$ is the second
smallest eigenvalue of $W^{-1/2}L_HW^{-1/2}$. Subtract the weighted
mean from $y$ and multiply the resulting vector by $W^{1/2}$.
This gives a vector perpendicular to the null vector $W^{1/2}\one$,
where $\one$ denotes the all-ones vector.

For the variation along a branch, fix its anchor at zero and let
$\mu_d$ be the least energy of a unit vector on its $d$ other
vertices. The longest possible branch has length $L=\max_j(s_j-1)$.
We shall use
\[
 \mu_d=2-2\cos\frac{\pi}{2d+1}\quad(d\ge1),\qquad
 \Lambda=\left(\frac{1}{\mu_L}+\frac{2}{\rho}\right)^{-1}.
\]

\begin{theorem}\label{th:core}
The minimum gap satisfies $\Lambda\le\gap<6\Lambda$.
Take the balanced tree and any tree with a branch of length $L$.
At least one of them has gap less than $6\Lambda$.
\end{theorem}
\begin{proof}
\emph{Lower bound.}
We first verify the formula for $\mu_d$. On a branch with values
$v_0=0,v_1,\ldots,v_d$ we need the best constant in
\[
       \mu_d\sum_{i=1}^d v_i^2\le\sum_{i=1}^d(v_i-v_{i-1})^2 .
\]
The matrix of the form on the right has diagonal $2,\ldots,2,1$,
entries $-1$ just above and below it, and zeros elsewhere. For
$d=1$ it is $(1)$. Set $v_i=\sin(i\pi/(2d+1))$. The sine addition
formula gives the eigenvalue $\mu_d$ at the interior vertices,
and $v_{d+1}=v_d$ gives the last row. This vector is positive.
Subtracting the matrix from twice the identity gives an irreducible
nonnegative matrix. By the Perron--Frobenius theorem the positive
vector above corresponds to its largest eigenvalue. Thus $\mu_d$
is the smallest eigenvalue of the original matrix.

Now fix $T\in\calF$ and a vector $z$. Restrict $z$ to the core
to obtain $y$, and extend $y$ by its anchor values to obtain
$\widetilde y$. The difference $z-\widetilde y$ vanishes on the
core. On each branch it has the same successive differences as
$z$. Since $\mu_d\ge\mu_L$ for $d\le L$, summing the branch
inequalities gives
\[
 \|z-\widetilde y\|^2\le\E_{\rm out}/\mu_L ,
 \qquad \E_{\rm out}=\E_T(z)-\E_H(y).
\]
At either endpoint of path $j$, the longest branch has length
$s_j-1\le2\lfloor s_j/2\rfloor$. Hence $w_i(T)\le2w_i^*$ even
if several paths end at $i$. Taking $b$ to be the mean of $y$
with weights $w_i^*$ gives
\[
 \|\widetilde y-b\one\|^2
 =\sum_i w_i(T)(y_i-b)^2\le 2\E_H(y)/\rho .
\]
For constant $y$ both sides vanish. Using $b$ as a trial centre
for $z$, we obtain
\[
 \sqrt{\V_T(z)}
 \le\|z-\widetilde y\|+\|\widetilde y-b\one\|
 \le\sqrt{\E_{\rm out}/\mu_L}+\sqrt{2\E_H(y)/\rho}
 \le\sqrt{\E_T(z)/\Lambda}.
\]
The last inequality is Cauchy--Schwarz. Minimizing the quotient
over nonconstant $z$ and then over $T$ gives $\gap\ge\Lambda$.

\emph{Upper bound.}
The constant extension of a minimizing core vector on $T_0$
gives $\lambda(T_0)\le\rho$. For the other tree start at the tip
of a branch of length $L$, follow it to its anchor, cross the
core to the other endpoint of the added path, and take one more
edge along the branch there. The anchors are distinct, so this
path contains at least $L+3$ vertices.

On a path of $m$ vertices the vector with entries
$\cos((i-1/2)\pi/m)$, $1\le i\le m$, has mean zero and eigenvalue
$2-2\cos(\pi/m)$. Take $m=L+3$ consecutive vertices and extend
these values constantly into every component attached to them.
The energy stays the same. For each trial centre the sum of
squared deviations can only increase, so the same holds for its
minimum. The resulting upper bound for the gap, divided by $\mu_L$,
is
\[
      \left(\frac{\sin(\pi/(2L+6))}{\sin(\pi/(4L+2))}\right)^2<4 .
\]
For $L=1$ the ratio is below one. For $L\ge2$ use the decrease of
$\sin x/x$ on $(0,\pi)$ and $(4L+2)/(2L+6)<2$. If $\alpha$ is
the smaller of the two gaps, then $\alpha\le\rho$ and
$\alpha<4\mu_L$. Thus
$\alpha/\Lambda=\alpha/\mu_L+2\alpha/\rho<4+2$.
\end{proof}

A longest branch gives a useful test vector. Must some minimizing
tree give one endpoint of each path as long a branch as possible?
Even a single added path can force a different choice.

\begin{example}[A strict interior minimum]\label{ex:interior}
Take the path $0,1,\ldots,8$ as core and join $1$ to $7$ by an
added path of five edges. The split $(2,2)$ has gap below $33/500$.
Both extreme splits have gap above $33/500$.

We can check this with rational arithmetic. Subtracting $33/500$
from the diagonal of $L_T$ shifts each eigenvalue down by that
amount. We count the negative eigenvalues of the shifted matrix
by eliminating leaves. Start each vertex at its degree minus
$33/500$. When a leaf has current diagonal entry (or \emph{pivot})
$d\ne0$, remove it and subtract $1/d$ from its neighbour's entry.
Indeed, completing the square in the leaf coordinate separates
a square with coefficient $d$ and makes exactly this change to the
remaining form. Such a change of coordinates preserves the
\emph{inertia}, the counts of positive, negative and zero eigenvalues.

\needspace{10\baselineskip}
Eliminate both branches from their tips, then the core from $0$
to $8$. All branch pivots are positive and no pivot is zero.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
Split & Core vertices with negative pivots & Gap compared with $33/500$\\
\midrule
$(1,3)$ & $4$   & above\\
$(2,2)$ & $3,8$ & below\\
$(3,1)$ & $3$   & above\\
\bottomrule
\end{tabular}
\end{center}
The zero eigenvalue of $L_T$ accounts for one negative pivot in
each row. Only the middle split has a second negative pivot.
\end{example}

\paragraph{The two paths in the introduction.}
The same calculation verifies the comparison for two added paths
of four edges on the core $ab$. Shift by $3/10$ and eliminate
each branch from its tip. The pivots are positive, $7/10$ at a
leaf and $17/10-10/7=19/70$ at the next vertex of a branch of
length two. Including the unit added to the degree of the anchor,
the net reduction there is $10/7-1=3/7$ for length one and
$70/19-1=51/19$ for length two.

The remaining matrix on $a,b$ has off-diagonal entries $-1$.
With one long branch at each end, both diagonal entries are
$7/10-3/7-51/19<-1$, so both eigenvalues are negative. With both
long branches at the same end, the diagonal entries are
$7/10-2(51/19)$ and $7/10-2(3/7)$. Their product is less than
one, so the determinant is negative and just one eigenvalue is
negative. Thus the gap is below $3/10$ in the first case and
above it in the second.

%% file: approximation.tex
\section{Finding a tree within a factor of two plus epsilon}\label{sec:approx}

How can we get a lower bound on the gap without trying every
split? Suppose that at \emph{both} ends of an added path we put
the longest branch that either end could keep. By shortening the
two branches we can realize any split of that path. Doing this for
all paths gives a tree $U$ containing every feasible tree as a
subtree, up to the names of the branch vertices.

For a subtree $T$ of $U$ we have $\lambda(U)\le\lambda(T)$.
As in the proof of Theorem~\ref{th:core}, extend a test vector
on $T$ constantly into each component of $U$ attached to $T$.
Its energy is unchanged and its sum of squared deviations cannot
decrease. The difficulty is in going back. Trimming $U$ can
remove most of the variation of a vector attaining $\lambda(U)$.
We shall choose both the enlargement and the vertices to keep.

\begin{theorem}\label{th:approx}
For rational $0<\varepsilon\le1$ there is a deterministic algorithm
that returns a number $b$ and a tree $T\in\calF$ satisfying
\[
             b\le\gap\le\lambda(T)\le(2+\varepsilon)b .
\]
Its running time is $(2/\varepsilon)^{O(1/\varepsilon)}$ times
a polynomial in the input size.
The lower bound $b$ can be represented as a real algebraic number.
\end{theorem}

\subsection{Choosing which branches to trim}

Allow some splits to be fixed in advance. On every remaining path
$j$ the first vertex at each end must stay. This leaves $c_j=s_j-2$
vertices to distribute. Give each end a further $c_j$ vertices
in the enlarged tree $U$. Call these further vertices a \emph{tail}.
Thus path $j$ has two tails, both empty when $s_j=2$. Write $B$ for
the part common to all choices, consisting of the core, the fixed
branches and the first vertex at each end of every remaining path.

Keeping one whole tail of each pair gives $n$ vertices and realizes
one of the two extreme splits on each remaining path. We recover
the input labels by reading the internal vertices in path order.
For the moment we assume that no single tail accounts for a large
fraction of the vertices.

\begin{lemma}\label{lem:tails}
If $c_j\le \delta n$ for all remaining paths, with $0<\delta<1$,
one can choose one tail per pair so that the resulting tree $T$
satisfies $\lambda(T)\le 2\lambda(U)/(1-\delta)$.
\end{lemma}
\begin{proof}
Let $f$ be a mean-zero unit eigenvector for $\lambda(U)$. Deleting
tails only removes terms from the energy of $f$. We need to retain
at least $(1-\delta)/2$ of its sum of squared deviations.

Choose one tail of each pair independently, with probability $1/2$
for each side. Let $S$ be the sum of the retained entries of $f$
and $Q$ the sum of their squares. The retained mean is $S/n$,
so the quantity we want to keep large is $Q-S^2/n$. This correction
for the mean is where the lengths of the tails enter.

Denote the corresponding sums on $B$ by $S_B,Q_B$, and the sums
of entries on the two tails of path $j$ by $A_j,B_j$. Each tail
entry contributes to $Q$ with probability $1/2$, and
$S_B+\sum_j(A_j+B_j)=0$. Thus
\[
  \mathbb E Q=\tfrac12(1+Q_B),\qquad
  \mathbb E S=\tfrac12 S_B,\qquad
  \mathbb E S^2=\tfrac14\left(S_B^2+\sum_j(A_j-B_j)^2\right).
\]
For the last equality, the choice between $A_j$ and $B_j$ has
variance $(A_j-B_j)^2/4$, and independence lets us add these
variances. By Cauchy--Schwarz, $S_B^2\le nQ_B$. Each difference
$A_j-B_j$ is a signed sum of $2c_j\le2\delta n$ entries. The same
inequality on each pair therefore gives
$\sum_j(A_j-B_j)^2\le2\delta n(1-Q_B)$. It follows that
\begin{equation}\label{eq:tails}
 \mathbb E\,\V_T(f|_T)=\mathbb E(Q-S^2/n)
 \ \ge\ \tfrac12+\tfrac14 Q_B-\tfrac\delta2(1-Q_B)
 \ \ge\ (1-\delta)/2 .
\end{equation}

We now choose the tails one pair at a time. For each of the two
choices compute the expected value of $Q-S^2/n$ with that choice
fixed and the remaining pairs still random. To find the conditional
means of $Q$ and $S$, add the sums on the vertices already kept
to half the corresponding sums on the undecided pairs. For the
conditional second moment of $S$, square its conditional mean and
add $(A_j-B_j)^2/4$ for each undecided pair.

The two trial expectations average to the current expectation.
Choosing the larger one, with either fixed choice in a tie, preserves
the bound in~\eqref{eq:tails}. At the end this bound holds for the
actual sum of squared deviations. Dividing the retained energy,
at most $\lambda(U)$, by that sum proves the lemma.
\end{proof}

\paragraph{What can go wrong with one long tail?}
Take a core edge and one added path with $s$ internal vertices.
Every feasible tree is a path on $s+2$ vertices. Giving each end
the longest branch produces a path on $2s$ vertices. By the path
eigenvalue formula in Section~\ref{sec:core}, the ratio of the
feasible gap to the enlarged gap tends to four. We avoid this
loss by asking each enlargement to cover only a short interval
of splits on a long path.

\subsection{Grouping the possible breaks on long paths}

\begin{proof}[Proof of Theorem~\ref{th:approx}]
Put $\delta=\varepsilon/8$. Call path $j$ \emph{long} if
$c_j>\delta n$ and \emph{short} otherwise. Since $\sum_j c_j<n$,
there are fewer than $1/\delta$ long paths. We can afford to
choose a block of splits separately for each of them.

\paragraph{Choose an enlarged tree.}
Set
\[
                       q=\lfloor\delta^4 n/24\rfloor .
\]
On each long path partition the possible first lengths
$1,\ldots,s_j-1$ into consecutive blocks of $q+1$ integers,
allowing a shorter final block. For a block $[l,r]$, put $r$
vertices on the first branch and $s_j-l$ on the second. These are
the two largest lengths needed in this block. For any first
length $i$ in it, we can trim $r-i$ vertices from the first branch
and $i-l$ from the second. The excess is always $r-l\le q$
(Figure~\ref{fig:block}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.73cm,y=.75cm,every node/.style={font=\small},
 anchorv/.style={circle,draw=ink,fill=white,inner sep=1pt,minimum size=5mm},
 kept/.style={circle,fill=sea,inner sep=2.1pt},
 gone/.style={circle,draw=rust,fill=white,inner sep=1.9pt}]
\foreach \r/\lab/\a/\b in {0/{Enlarged}/4/4,-1/{Split $(2,4)$}/2/4,-2/{Split $(3,3)$}/3/3,-3/{Split $(4,2)$}/4/2}{
 \node[anchor=east] at (-5.85,\r) {\lab};
 \draw[very thick,ink] (-1,\r)--(1,\r);
 \foreach \s/\v/\k in {-1/a/\a,1/b/\b}{
  \draw[thick,sea] (\s,\r)--({\s*(1+\k)},\r);
  \ifnum\k<4
    \draw[rust,densely dashed] ({\s*(1+\k)},\r)--({\s*5},\r);
  \fi
  \node[anchorv] at (\s,\r) {$\v$};
  \foreach \i in {1,...,4}{
    \ifnum\i>\k
      \node[gone] at ({\s*(1+\i)},\r) {};
    \else
      \node[kept] at ({\s*(1+\i)},\r) {};
    \fi
  }
 }
}
\end{tikzpicture}
\caption{An added path with six internal vertices and core edge $ab$.
The block $[2,4]$ calls for four vertices at each end. In each of
the last three rows we remove the two hollow vertices to obtain
the indicated split. The block is larger than the algorithm would
use on this small instance.}
\label{fig:block}
\end{figure}

Try every tuple of blocks, one per long path, giving both ends
of each short path a full tail as in Lemma~\ref{lem:tails}. Each enlarged
tree has at most $2n$ vertices. Every feasible tree occurs in some
enlargement, since its first lengths determine a tuple of blocks.
Choose an enlarged tree $U$ of least gap and set $b=\lambda(U)$.
In particular the enlargement containing an optimal tree has gap
at most $\gap$, so $b\le\gap$.

\paragraph{Fix the long paths.}
Use the left endpoint $l$ of each chosen block as the first length.
This removes at most $q/\delta\le\delta^3n/24$ vertices in all.
For the remaining tree $U'$ we claim that
\[
                         \lambda(U')\le b/(1-\delta).
\]
There is nothing to prove if $U'=U$. Otherwise a long path gives
a path of length $d\ge\delta n$ in $U$, running from one branch
tip to the other through the core. Put the values $0,\ldots,d$
along this path and extend them constantly off it. The energy
is $d$, and the path alone contributes at least $d(d+1)(d+2)/12$
to the sum of squared deviations. Hence $b\le12/(\delta^2n^2)$.

This upper bound limits how much a single entry can contribute.
Let $f$ be a mean-zero unit eigenvector of $U$ for $b$. The path
joining a maximum of $f$ to a minimum has fewer than $2n$ edges.
Summing the successive differences and applying Cauchy--Schwarz
gives
\[
       (\max f-\min f)^2\le 2n b\le24/(\delta^2 n).
\]
Use the mean $m$ of $f$ on $U'$ as a trial centre on $U$. Then
$\sum_{v\in U}(f_v-m)^2\ge1$ because the best centre on $U$ is
zero. Since $m$ lies between the extreme values of $f$, each
removed term is at most the squared range. Thus
\[
 \V_{U'}(f|_{U'})\ge 1-\frac{\delta^3 n}{24}\frac{24}{\delta^2 n}
                  =1-\delta .
\]
The energy is at most $b$, which proves the claim.

\paragraph{Finish the short paths.}
With the long splits fixed, $U'$ has exactly the form required
by Lemma~\ref{lem:tails}. The lemma gives a feasible tree $T$ with
\[
 \lambda(T)\le\frac{2\lambda(U')}{1-\delta}
             \le\frac{2b}{(1-\delta)^2}\le(2+\varepsilon)b .
\]
Indeed, $(1-\delta)^2\ge1-\varepsilon/4$ and
$(2+\varepsilon)(1-\varepsilon/4)\ge2$ for $0<\varepsilon\le1$.

Each long path has at most $1+24/\delta^4$ blocks because
$q+1>\delta^4n/24$, even when $q=0$. There are therefore at most
$(1+24/\delta^4)^{1/\delta}=(2/\varepsilon)^{O(1/\varepsilon)}$
enlargements. It remains to justify the cost of the numerical
comparisons, including ties.

\paragraph{Exact computations.}
We represent a real algebraic number by a nonzero integer
polynomial and a rational interval isolating one real root.
For sign tests we can remove repeated factors by dividing by
the greatest common divisor of the polynomial and its derivative.
Root isolation, comparison and sign evaluation take polynomial
bit time~\cite[Sections~5 and~6]{algebraic}.

For each enlargement compute the characteristic polynomial of
its Laplacian by interpolation at $0,\ldots,2n$. Its degree is
at most $2n$. Expanding the determinant bounds each coefficient
in absolute value by $(2n)!(2n+1)^{2n}$, so the coefficients and
sample values have polynomial bit length. Isolate the smallest
positive root in each case and compare these roots to find $U$
and $b$.

For the tail choices recompute the gap of $U'$, which may differ
from $b$. Subtract it from the diagonal of the Laplacian of $U'$
and find a maximal nonsingular minor by elimination. A candidate
pivot is nonzero exactly when bordering the current minor by the
candidate row and column gives a nonzero determinant. Set one free
coordinate to one and the others to zero. Cramer's rule gives a
nonzero eigenvector even for a multiple eigenvalue.

The same determinant bound applies to the minors. Clearing their
common denominator gives a mean-zero vector of polynomials evaluated
at one algebraic number. The conditional comparisons are homogeneous
quadratic comparisons in this vector, so normalization is unnecessary.
The degrees and coefficient bit lengths remain polynomial, giving
polynomial bit complexity per tree.
\end{proof}

%% file: hardness.tex
\section{Hardness of the minimum gap problem}\label{sec:hard}

The algorithm in Section~\ref{sec:approx} returns both a tree
and a lower bound. How close can we bring the two together?
We ask first whether we can tell on which side of a prescribed
threshold the minimum lies, and then whether we can make the
relative error arbitrarily small.

The \emph{decision problem} takes the explicit input of
Section~\ref{sec:intro} and a positive rational $t$ in binary.
It asks whether $\gap\le t$. A \emph{polynomial-time approximation
scheme} would return, for each fixed $\eta>0$, a feasible tree
of gap at most $(1+\eta)\gap$ in time polynomial in the instance
size.

\begin{theorem}\label{th:hard}
The decision problem is NP-complete even when each added path has
four edges, no two added paths have the same pair of endpoints,
and every feasible tree has diameter six. The problem remains
NP-complete for pairwise vertex-disjoint added paths of four edges
when every feasible tree has diameter eight.
\end{theorem}

\begin{theorem}\label{th:noptas}
Unless $\mathrm P=\mathrm{NP}$ there is no polynomial-time
approximation scheme for finding a tree of minimum gap. This holds
even for pairwise vertex-disjoint added paths of four edges.
\end{theorem}

Both proofs start with two adjacent vertices, the \emph{hubs},
each carrying many leaves. A vector that is nearly constant on
each side can vary across the edge between the hubs at little
cost relative to its sum of squared deviations. To see how the
breaks affect the gap, we eliminate all vertices except the hubs
from a shifted Laplacian. In the resulting expression the linear
term counts the vertices assigned by the breaks. Its sum is fixed.
The quadratic term distinguishes even assignments from uneven
ones. We first identify a problem in which just such a sum of
squares records the answer.

\subsection{An orientation problem on cubic graphs}

Let $G$ be a simple \emph{cubic} graph on $h$ vertices. Thus
every vertex has degree three and there are $3h/2$ edges. An
\emph{orientation} chooses a direction for each edge. The
\emph{indegree} $k_i$ of $i$ counts the edges directed into it.
A \emph{source} has indegree zero and a \emph{sink} has indegree
three. Let $C$ count the sources and sinks together and let $C^*$
be its maximum over all orientations.

Kelk, Pardi, Scornavacca and van Iersel~\cite[Lemma~1 and
Corollary~1]{kelk} prove that maximizing $C$ is NP-hard and admits
no polynomial-time approximation scheme unless $\mathrm P=\mathrm{NP}$.
They trace the reduction from maximum cut to a sketch by
McQuillan~\cite{mcquillan}. We give a direct count to keep track
of the decision threshold.

A cut partitions the vertices into sets $U$ and $W$. Its size $x$
counts edges with one endpoint in each set. Write $x^*$ for the
largest cut size. We claim that $C^*=x^*-h/2$.

\begin{itemize}
\item From a cut, direct the crossing edges from $U$ to $W$ and
the remaining edges arbitrarily. We would like every vertex of
$U$ to be a source and every vertex of $W$ a sink. An edge within
$U$ can spoil this at its head only, and an edge within $W$ at
its tail only. Hence $C\ge h-(3h/2-x)=x-h/2$.
\item From an orientation, put the vertices of indegree zero or
one in $U$ and the others in $W$. Charge each edge within $U$
to its head and each edge within $W$ to its tail. A charged vertex
in $U$ has just one incoming edge, and a charged vertex in $W$
has just one outgoing edge. Thus only vertices that are neither
sources nor sinks receive a charge, and each receives at most one.
It follows that $3h/2-x\le h-C$, or $x\ge h/2+C$.
\end{itemize}
Taking maxima proves the claim. A cut threshold therefore gives
a source and sink threshold by subtracting $h/2$. Here we use
hardness for simple graphs of degree exactly three
\cite[Section~4, following Theorem~4.2]{cubic}. The second
construction also gives $x^*-x\le C^*-C$.

Each edge contributes one to the total indegree. Also
$k_i(3-k_i)$ is zero at a source or sink and two at every other
vertex. Summing gives
\begin{equation}\label{eq:cubic}
 \sum_i k_i=\frac{3h}{2},\qquad
 \sum_i k_i^2=\frac{5h}{2}+2C .
\end{equation}
Thus gaining one source or sink increases the sum of squares by
exactly two. We shall need to distinguish this increment from the
error in the spectral calculation.

\subsection{Encoding a direction by a break}

One added path of four edges can assign its middle vertex to
either endpoint. To encode a direction of $ij$, we give the
middle vertex to the end towards which $ij$ points. For the
approximation result we will use several copies of this choice.

Choose integers $1\le p\le h$ and $D\ge1024$, and put $P=Dhp$.
The same parameter $p$ controls both the length of a path in the
core and the number of copies of an edge. Begin the core as follows.
\begin{itemize}
\item Join the hubs $a,b$ by an edge and attach $P$ separate
leaves to each hub.
\item For every $i\in V(G)$ add a path of $p$ edges from $a$ to a
new vertex $v_i$. Call it the \emph{stem} of $i$ and call $v_i$
its tip. The stems meet only at $a$.
\end{itemize}
Make $p$ copies of each edge $ij\in E(G)$. Each copy specifies one
added path with three new internal vertices. We use two ways of
choosing its endpoints, indexed by $\ell$ (Figure~\ref{fig:hubs}).
\begin{itemize}
\item For $\ell=1$ join $v_i$ and $v_j$ directly by the added path.
\item For $\ell=2$ first attach a new leaf to each of $v_i,v_j$
as part of the core. Join these two leaves by the added path.
Each copy has its own two leaves, so the added paths are pairwise
vertex-disjoint.
\end{itemize}
After the break the two lengths, measured from the stem tips,
are $\ell$ and $\ell+1$. For $\ell=2$ these lengths include the
edges to the private leaves. Direct each copy towards its longer
branch. From now on $k_i$ denotes the \emph{normalized indegree}
of $i$, the number of copies directed into $i$ divided by $p$.
We still have $0\le k_i\le3$ and $\sum_i k_i=3h/2$. For $p=1$
these are ordinary indegrees. For $p>1$ the copies can disagree,
giving fractional $k_i$ for which the second identity
in~\eqref{eq:cubic} need not hold.

For exact decision we use $p=1$ with each value of $\ell$.
For approximation we use $p=h$ and $\ell=2$. In either case the
sorted degrees are independent of the breaks. Even after we remove
all leaves, $a$ is adjacent to $b$ and to the first vertex of every
stem. Thus no feasible tree is a caterpillar.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
 dot/.style={circle,draw=ink,fill=white,inner sep=1.7pt,minimum size=5mm}]
\node[dot] (a) at (0,0) {$a$};
\node[dot] (b) at (-2.4,0) {$b$};
\draw[ink,very thick] (a)--(b);
\foreach \hub/\x in {a/0,b/-2.4}{
 \foreach \k in {-1,0,1}{
  \draw[ink] (\hub)--(\x+.54*\k,-1.05) node[fill=white,circle,draw=ink,inner sep=1.3pt] {};
 }
 \node at (\x,-1.46) {$P$ leaves};
}
\node[dot] (i) at (3.65,1.18) {$v_i$};
\node[dot] (j) at (3.65,-1.18) {$v_j$};
\draw[ink,thick] (a)--node[above,sloped] {$p$ edges} (i);
\draw[ink,thick] (a)--node[below,sloped] {$p$ edges} (j);
\draw[ink,densely dotted,very thick] (a)--(2.75,0);
\node[ink,fill=white] at (1.72,0) {other stems};
\coordinate (x) at (5.2,1.18);
\coordinate (y) at (5.9,0);
\coordinate (z) at (5.2,-1.18);
\draw[sea,very thick] (i)--(x)--(y) (z)--(j);
\draw[rust,dashed,thick] (y)--(z);
\foreach \v in {x,y,z} \fill[sea] (\v) circle (2.1pt);
\node[align=left,anchor=west] at (6.26,0) {One copy of $ij$\\directed to $i$};
\end{tikzpicture}
\par\medskip
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
 dot/.style={circle,draw=ink,fill=white,inner sep=1.7pt,minimum size=5mm}]
\node[dot] (i) at (0,0) {$v_i$};
\node[dot] (j) at (9,0) {$v_j$};
\node[dot,label=above:{private endpoint}] (l) at (1.6,0) {};
\node[dot,label=above:{private endpoint}] (r) at (7.4,0) {};
\coordinate (x) at (3.05,0);
\coordinate (y) at (4.5,0);
\coordinate (z) at (5.95,0);
\draw[ink,thick] (i)--(l) (j)--(r);
\draw[sea,very thick] (l)--(x)--(y) (z)--(r);
\draw[rust,dashed,thick] (y)--(z);
\foreach \v in {x,y,z} \fill[sea] (\v) circle (2.1pt);
\end{tikzpicture}
\caption{One copy of the edge $ij$, directed to $i$. Removing the
dashed edge puts two of the three filled vertices on the $i$ side.
Above, the added path joins the stem tips $v_i,v_j$ directly
($\ell=1$). Below, it joins two private leaves of the core
($\ell=2$). Counting from the stem tips gives lengths $2,1$ above
and $3,2$ below.}
\label{fig:hubs}
\end{figure}

\subsection{How much does one stem contribute?}

We test a trial value $t$ by counting the negative and zero
eigenvalues of $L_T-tI_n$, where $I_n$ is the identity matrix of
order $n$. As in Example~\ref{ex:interior}, each negative eigenvalue
counts a Laplacian eigenvalue below $t$. We work throughout on
\[
                 I=\left[\frac{3}{2P},\frac{2}{P}\right].
\]
Lemma~\ref{lem:test} will show that every gap in this construction
lies in $I$.

We first eliminate the branches, then each stem as a block.
For a symmetric matrix with positive definite upper left block
$A$, upper right block $N$ and lower right block $J'$, completing
the square separates the form with matrix $A$ from the form with
matrix $J'-N^{\mathsf T}A^{-1}N$. The latter matrix is the
\emph{Schur complement} of $A$. Since the separated block is
positive definite, all negative and zero eigenvalues are accounted
for by the Schur complement.

\paragraph{Eliminating a branch.}
Let $f_r$ be the net reduction in a vertex's diagonal entry when
we attach a branch of length $r$ there and eliminate it. The new
edge adds one to the diagonal. After eliminating the farthest
$r-1$ vertices, the pivot at the nearest vertex is $1-t-f_{r-1}$.
Eliminating this pivot subtracts its reciprocal. Thus
\begin{equation}\label{eq:branches}
 f_0=0,\qquad f_r=\frac{1}{1-t-f_{r-1}}-1
                 \qquad (1\le r\le3).
\end{equation}
For example, $f_1=t/(1-t)$ and $f_2=t(2-t)/(1-3t+t^2)$.
Since $0<t\le1/100$, substitution gives $f_1\le1.1t$,
$f_2\le2.2t$ and $f_3\le4t$. Every pivot used here is at least
$0.96$. A prime denotes differentiation in $t$. The recursion
$f_r'=(1+f_{r-1}')/(1-t-f_{r-1})^2$ gives $0<f_r'\le4$ for
$1\le r\le3$, using $1/0.96^2<1.1$.

A change of direction replaces one short branch by a long one at
one tip and makes the reverse change at the other. Subtracting
successive terms of~\eqref{eq:branches} gives
\[
 f_{r+1}-f_r=\frac{f_r-f_{r-1}}{(1-t-f_r)(1-t-f_{r-1})}
 \quad(r=1,2).
\]
Starting with $t\le f_1-f_0\le1.1t$, we obtain
$t\le f_{\ell+1}-f_\ell\le2t$ for both constructions.

\paragraph{Eliminating a stem.}
With the hub fixed at zero, the stem has the $p$-by-$p$ matrix
$K$ from the branch calculation in Section~\ref{sec:core}. Its
diagonal is $2,\ldots,2,1$ and its neighbouring entries are $-1$,
with $K=(1)$ for $p=1$. Let $e_i$ be the coordinate vectors in
$\R^p$. At a tip of normalized indegree $k$ there are $pk$ long
branches and $3p-pk$ short ones. Their combined reduction at
the tip is $3pf_\ell+pk(f_{\ell+1}-f_\ell)$. Accordingly put
\[
 c=p(f_{\ell+1}-f_\ell),\qquad
 Z_k=t I_p+(3pf_\ell+ck)e_p e_p^{\mathsf T},\qquad
 A_k=K-Z_k.
\]
Here $Z_k$ includes the shift at all stem vertices. The remaining
stem block $A_k$ meets the hub only through its first coordinate.
When $A_k$ is positive definite, eliminating it gives the net
reduction at the hub
\[
                     R(k)=(A_k^{-1})_{11}-1 .
\]
The one subtracted here accounts for the edge joining the stem
to the hub. We suppress the dependence on $t$ and allow every
real $k$ in $[0,3]$ in the next estimates.

\begin{lemma}\label{lem:response}
For $t\in I$ and $0\le k\le3$ the matrix $A_k$ is positive definite,
$0\le R(k)\le26pt$ and $0\le\partial_t R(k)\le52p$.
There are positive coefficients $U,W,d$ depending only on $p,t,\ell$
such that
\begin{equation}\label{eq:response}
 R(k)=R(0)+Uk+W\frac{k^2}{1-dk},\qquad
 W\ge p^3 t^2,\qquad 0<d\le\frac{8p}{Dh}.
\end{equation}
\end{lemma}
\begin{proof}
Direct multiplication gives $(K^{-1})_{ij}=\min(i,j)$. The extra
diagonal term at the tip is
$(3p-pk)f_\ell+pk f_{\ell+1}\le12pt$, so the nonnegative
diagonal entries of $Z_k$ sum to at most $13pt$. The largest
row sum of $K^{-1}Z_k$ is therefore at most
$13p^2t\le26/D<1/2$, using $p\le h$. This bounds the absolute
values of its eigenvalues. The similar symmetric matrix
$K^{-1/2}Z_kK^{-1/2}$ has the same eigenvalues. Subtracting it
from $I_p$ gives a positive definite matrix, and multiplying on
both sides by $K^{1/2}$ gives $A_k$.

The convergent series
\[
           A_k^{-1}=\sum_{r\ge0}(K^{-1}Z_k)^r K^{-1}
\]
has nonnegative terms. Multiplication by $K^{-1}Z_k$ reduces the
largest entry of any nonnegative column by a factor of at least
two. The first column of $K^{-1}$ consists of ones, and no entry
of $K^{-1}$ exceeds $p$. Hence the first column of $A_k^{-1}$
has entries between one and two, and all entries are at most $2p$.
Taking entry $(1,1)$ in
$A_k^{-1}-K^{-1}=K^{-1}Z_k A_k^{-1}$ gives
$0\le R(k)\le 2\cdot13pt$. Differentiating the inverse yields
\[
 \partial_t R(k)=e_1^{\mathsf T} A_k^{-1} Z'_k A_k^{-1} e_1 .
\]
The diagonal entries of $Z'_k$ are nonnegative and sum to at most
$p+3p\cdot4=13p$. The bound on the first column now gives
$\partial_t R(k)\le52p$.

Only the last diagonal entry of $A_k$ depends on $k$. Write
$G_0=A_0^{-1}$, $g=(G_0)_{pp}$ and $f=(G_0)_{1p}$. The series
gives $p\le g\le2p$ and $1\le f\le2$. Set $d=cg$. Since
$pt\le c\le2pt$, we have $d\le4p^2t\le8p/(Dh)$ and $dk<1$.
The change $A_k=A_0-ck e_p e_p^{\mathsf T}$ has rank at most one.
Multiplication by $A_k$ verifies the inverse formula
\[
 A_k^{-1}=G_0+\frac{ckG_0 e_p e_p^{\mathsf T}G_0}{1-cgk}.
\]
Taking entry $(1,1)$ and separating its linear term gives
\[
 R(k)-R(0)=\frac{cf^2 k}{1-cgk}
          =cf^2 k+c^2gf^2\frac{k^2}{1-dk}.
\]
Thus $U=cf^2$ and $W=c^2gf^2\ge p^3t^2$, as required.
\end{proof}

\subsection{A test for the spectral gap}

Eliminating the $P$ leaves of each hub reduces its diagonal by
$P f_1$. The edge between the hubs contributes one to each
diagonal. Put $B=t+P f_1$, so that before we account for the
stems both diagonal entries are $1-B$. For the normalized
indegrees $\boldsymbol k=(k_i)_{i\in V(G)}$ define
\[
      F_{\boldsymbol k}(t)=B-1-\frac1{B-1}+\sum_i R(k_i).
\]
Eliminating the hub $b$ will leave just $-F_{\boldsymbol k}(t)$
at $a$. We shall use both the sign of this quantity and a bound
on how quickly it changes.

\begin{lemma}\label{lem:test}
The gap $\lambda(T)$ is the unique zero of $F_{\boldsymbol k}$ in
$I$. On this interval $0<F'_{\boldsymbol k}\le30P$.
For every feasible vector $\boldsymbol k$,
\begin{align}
 F_{\boldsymbol k}(t)
  &= F_0(t)+W\left(\sum_i k_i^2+E_{\boldsymbol k}(t)\right),
       & 0\le E_{\boldsymbol k}(t)&\le432p/D,\label{eq:score}\\
 F_0(t)&=B-1-\frac1{B-1}+hR(0)+\frac{3h}{2}U .\notag
\end{align}
Here $F_0$ is independent of the splits.
\end{lemma}
\begin{proof}
The branch pivots are positive and the stem blocks are positive definite. After
their elimination the matrix on $a,b$ is
\[
       \begin{pmatrix}1-B-\sum_i R(k_i)&-1\\-1&1-B\end{pmatrix}.
\]
Since $B\ge3/2$, the pivot $1-B$ at $b$ is negative. It leaves
$-F_{\boldsymbol k}(t)$ as the last pivot. The zero eigenvalue of
$L_T$ accounts for one negative eigenvalue of $L_T-tI_n$.
The last pivot tells us whether there is a second one. In particular
\[
  F_{\boldsymbol k}(t)>0\ \Longleftrightarrow\ \lambda(T)<t,
  \qquad
  F_{\boldsymbol k}(t)=0\ \Longleftrightarrow\ \lambda(T)=t .
\]

At $t=3/(2P)$ we have $B\le1.51$ and
$\sum_iR(k_i)\le26hpt=39/D$, giving $F_{\boldsymbol k}(t)<0$.
At $t=2/P$ we have $B>2$ and hence $F_{\boldsymbol k}(t)>0$.
The derivative of $B-1-1/(B-1)$ is
$B'(1+1/(B-1)^2)$, positive and at most $15P$ since
$0<B'\le3P$. By Lemma~\ref{lem:response} the remaining derivatives
sum to at most $52hp$. Since $P=Dhp$ and $D\ge1024$, the derivative
of $F_{\boldsymbol k}$ lies in $(0,30P]$. This proves existence
and uniqueness of the zero as well as the derivative bound.

Finally sum~\eqref{eq:response} over the stems. The constant and
linear terms give $hR(0)+(3h/2)U$ for every choice of splits.
Writing $k_i^2/(1-dk_i)=k_i^2+dk_i^3/(1-dk_i)$ leaves the error
\[
  E_{\boldsymbol k}(t)=\sum_i\frac{d k_i^3}{1-dk_i}
  \le\frac{27hd}{1-3d}\le432p/D ,
\]
where $3d<1/2$ by Lemma~\ref{lem:response}.
\end{proof}

\subsection{A rational threshold at bounded diameter}

\begin{proof}[Proof of Theorem~\ref{th:hard}]
\emph{Verifying a certificate.}
The splits specify a candidate tree $T$. We can check
$\lambda(T)\le t$ by counting the nonpositive eigenvalues of
$L_T-tI_n$ with exact rational symmetric elimination. We need at
least two, counting multiplicity. Equivalently we can compare
the smallest positive root with $t$ as in
Theorem~\ref{th:approx}.

We can also check in polynomial time the restriction that
\emph{every} feasible tree has a prescribed even diameter $2r$.
To detect a larger diameter, consider each pair of vertices.
Their distance depends only on the splits on paths containing
one of them as an internal vertex. Enumerate the choices on these
at most two paths.

To detect a smaller diameter, use the following fact. A tree has
diameter at most $2r-1$ exactly when some edge has every vertex
within distance $r-1$ of at least one of its endpoints. For the
forward implication, cut a middle edge of a longest path. Each
resulting component has depth at most $r-1$ from its endpoint of
the cut edge. A vertex deeper than the path end on its side would
give a longer path to the opposite end. Conversely, routing via
the two endpoints gives a distance of at most $2(r-1)+1$.

Try each edge as this middle edge. If it belongs to an added path,
try each split of that path retaining the edge. Check the distances
for the core and any branches already fixed. On every remaining
path test independently whether some split brings all its vertices
within the required distance. These tests are independent because
a branch meets the rest of the tree only at its anchor. This
verifies the diameter restriction and completes the membership
argument.

\emph{Separating the two cases.}
Take $p=1$ and $D=1024$. Let $K_0$ be the required number of
sources and sinks. We may assume $1\le K_0\le h$, since other
thresholds are trivial. By~\eqref{eq:cubic} the sums of squares
for $C=K_0-1$ and $C=K_0$ differ by two. The error
in~\eqref{eq:score} is at most $432/1024<1$. Use the midpoint
of the two sums to define
\[
          F_{\rm ref}(t)=F_0(t)+W(5h/2+2K_0-1).
\]
This function depends only on the input parameters. We need a
single rational threshold that works for all orientations.

The coefficient of $W$ lies between zero and $9h$. By
\eqref{eq:response}, $F_{\rm ref}$ lies between $B-1-1/(B-1)$
and $B-1-1/(B-1)+hR(3)$. The endpoint estimates of
Lemma~\ref{lem:test} therefore give opposite signs at the ends
of $I$. Bisect using exact rational arithmetic until the endpoints
$l,r$ satisfy
\[
 F_{\rm ref}(l)\le0\le F_{\rm ref}(r),\qquad
                     r-l\le 1/(120P^3).
\]
Only the signs are needed for bisection. We need no monotonicity
of $F_{\rm ref}$. For $p=1$ all these functions are rational
functions of bounded degree. The $O(\log P)$ bisections use
numbers of polynomial bit length. Output $l$.

If $C\ge K_0$, the quadratic sum in~\eqref{eq:cubic} exceeds the
midpoint by at least one and the error is nonnegative. Hence
$F_{\boldsymbol k}(r)\ge W(r)\ge1/P^2$ by~\eqref{eq:response}
and~\eqref{eq:score}. Moving from $r$ back to $l$ decreases
$F_{\boldsymbol k}$ by at most $30P(r-l)\le1/(4P^2)$. Thus
$F_{\boldsymbol k}(l)>0$ and $\lambda(T)<l$. If $C<K_0$, then
\[
       F_{\boldsymbol k}(l)
        \le F_{\rm ref}(l)+W(l)(-1+432/D)<0 ,
\]
so $\lambda(T)>l$. It follows that $\gap\le l$ exactly when
$C^*\ge K_0$.

\emph{Checking the two diameters.}
Every vertex is within $\ell+2$ edges of $a$. There are $3h/2$
long branches and at most three per stem. Hence at least $h/2$
stems have a long branch. A simple cubic graph has $h\ge4$, so
we can choose two such stems. The long branch tips on them are
$2(\ell+2)$ edges apart via $a$. For $\ell=1$ this gives diameter
six, and simplicity of $G$ gives distinct endpoint pairs. For
$\ell=2$ the diameter is eight and the added paths are pairwise
vertex-disjoint. Both constructions have linear size.
\end{proof}

\subsection{Preserving an approximation}

\begin{proof}[Proof of Theorem~\ref{th:noptas}]
Separating consecutive integer scores need not give a useful
separation in relative gap. We now take $p=h$ and $\ell=2$.
Each stem has length $h$ and each edge of $G$ gives $h$ added
paths with private endpoints. This increases the coefficient
$W$ of the quadratic sum in~\eqref{eq:score}. For fixed $D$ the
construction has $O(Dh^2)$ vertices.

Put $t_*=\gap$. Suppose an algorithm returns a tree with normalized indegrees
$\boldsymbol k$ and gap at most $(1+\eta)t_*$. Both gaps belong
to $I$. Since $F_{\boldsymbol k}$ vanishes at the returned gap,
Lemma~\ref{lem:test} gives
\[
         F_{\boldsymbol k}(t_*)\ge-30P\eta t_*\ge-60\eta .
\]
For comparison take an ordinary orientation attaining $C^*$ and
direct all copies of each edge accordingly. Write $\boldsymbol k^*$
for its vector. Its tree has gap at least $t_*$, which gives
$F_{\boldsymbol k^*}(t_*)\le0$. This comparison does not require
the latter tree to minimize the gap.

Evaluate~\eqref{eq:score} for both vectors at $t_*$. Subtraction
cancels $F_0(t_*)$. The difference
$F_{\boldsymbol k^*}(t_*)-F_{\boldsymbol k}(t_*)$ is at most
$60\eta$, and the two errors differ by at most $432h/D$.
Since $W(t_*)\ge p^3/P^2=1/(D^2h)$, division gives
\begin{equation}\label{eq:loss}
       \sum_i(k_i^*)^2-\sum_i k_i^2
                \le(432/D+60\eta D^2)h .
\end{equation}

We still have to turn the fractional indegrees into an orientation.
Consider one edge. Let $x,y$ be the contributions from the other
edges at its endpoints, and let $z$ be the fraction of its copies
directed to the first endpoint. The affected terms sum to
$(x+z)^2+(y+1-z)^2$. This is convex in $z$, so at least one of
$z=0,1$ gives a sum as large as the current one. Direct all copies
that way and proceed to the next edge. The sum never decreases.
For the resulting ordinary orientation,~\eqref{eq:cubic} bounds
$2(C^*-C)$ by the right side of~\eqref{eq:loss}.

To convert this additive loss into a relative one, greedily
choose a vertex and discard it and its neighbours until no vertices
remain. Each choice discards at most four vertices, and no two
chosen vertices are adjacent. All can therefore be made sources,
so $C^*\ge h/4$. Given $0<\xi<1$, choose an integer $D\ge1024$
with $432/D\le\xi/4$ and then $\eta>0$ with $60\eta D^2\le\xi/4$.
We obtain $C^*-C\le\xi h/4\le\xi C^*$. Both parameters depend
only on $\xi$. A polynomial-time approximation scheme for the
trees would thus give one for the cubic orientation problem,
contrary to~\cite[Corollary~1]{kelk} unless $\mathrm P=\mathrm{NP}$.
\end{proof}

The longer stems that make~\eqref{eq:loss} useful also make the
diameter grow with $h$. The reduction for exact decision avoids
that growth because it need only separate consecutive scores.

%% file: averaging.tex
\section{Averaging with rounded transfers}\label{sec:average}

In exact averaging, repeating a single tree can give the slowest
decay of the error. What if an edge can carry only multiples of
a fixed unit? A small difference may then persist indefinitely.
We use the spectral gap to bound the error at a given time. In
Section~\ref{sec:final} we ask how much disagreement can remain
when the transfers stop.

The choice of what to round matters. Kashyap, Ba\c{s}ar and
Srikant~\cite[Sections~4 and~5]{kashyap} study randomized updates
of integer node values. Nedi\'c et al.~\cite[Section~V]{nedic2009}
round updated node values down. Guo and
Dimarogonas~\cite{guo} study continuous-time systems in which the
measured differences between neighbours are quantized. In discrete
load balancing, Friedrich, Gairing and Sauerwald~\cite{load}
control the rounding error accumulated on each edge. Here we
round a signed transfer using only the current difference across
that edge. Both endpoints must agree on the amount, since we want
to preserve the mean.

\paragraph{The update.}
A \emph{schedule} chooses a tree $T_t\in\calF$ at each step
$t=0,1,\ldots$. The choice may depend on the values seen so far.
A \emph{fixed schedule} specifies all trees in advance. A
\emph{periodic schedule} repeats a finite list of trees.
Initially
each vertex $v$ holds a value $x_v(0)$ in $[-A,A]$ on the grid
$u\mathbb Z$ of integer multiples of $u$, where $u>0$ and $A\ge0$.
Write $\bar x$ for the initial mean. We measure the error after
$t$ updates by the root-mean-square deviation $e_t$ from $\bar x$,
so $e_t^2=n^{-1}\sum_v(x_v(t)-\bar x)^2$.

Let $\Delta$ bound the degrees of all active trees and take
$0<\gamma\le1/(2\Delta)$. Let $Q$ round to the nearest grid
point, breaking ties towards zero. At each step all vertices
update simultaneously according to
\begin{equation}\label{rule}
  x_v(t+1)=x_v(t)-\sum_{w:vw\in E(T_t)}
                 Q\bigl(\gamma(x_v(t)-x_w(t))\bigr).
\end{equation}
For $u=1$, a proposed transfer of $1/2$ rounds to zero, and
$3/2$ rounds to one. The two endpoints see opposite signed
differences. Since $Q$ is odd even at ties, what one endpoint
sends the other receives, whether or not $\bar x$ is a grid point.

\begin{theorem}\label{th:round}
All values stay on the grid in $[-A,A]$ with mean $\bar x$. For
any $0<\beta\le\gap$ and $r=1-\gamma\beta$, every $t\ge0$ satisfies
\[
       e_t^2\le r^t e_0^2+
       (1-r^t)\frac{n-1}{4n}\frac{u^2}{\gamma^2\beta}.
\]
Only finitely many steps have a nonzero transfer.
\end{theorem}
\begin{proof}
\emph{Range and conservation.}
For a difference $d$, put $q=Q(\gamma d)$. If $q\ne0$, the tie
rule gives $\gamma|d|>u/2$. Thus $q$ has the sign of $d$ and
\[
                  |q|\le\gamma|d|+u/2<2\gamma|d|.
\]
Give the neighbour across this edge weight $q/d$, interpreted as
zero for $d=0$. These weights are nonnegative and sum to at most
$2\gamma\Delta\le1$ at each vertex. Giving the remaining weight
to the vertex itself writes its update as a convex combination.
The values stay in range. All transfers are grid multiples and
cancel in pairs in the total, proving the other two assertions.

\emph{Error after $t$ steps.}
Orient the active edges arbitrarily to record each transfer just
once. The \emph{incidence matrix} $D$ has one column per edge,
with $+1$ at its tail, $-1$ at its head and zeros elsewhere.
Put $z=x(t)-\bar x\one$. Now write $d=D^{\mathsf T}z$ for the
vector of differences and $q=Q(\gamma d)$ for the componentwise
rounded transfers. The next deviation vector is $z-Dq$.
Since $DD^{\mathsf T}=L_{T_t}$, the squared Euclidean operator
norm satisfies $\|D\|^2\le2\Delta\le1/\gamma$. Expanding the
square and then collecting the rounding errors gives
\begin{align}
 \|z-Dq\|^2
 &\le \|z\|^2-2\langle d,q\rangle+\|q\|^2/\gamma\notag\\
 &= \|z\|^2-\gamma\|d\|^2+\|\gamma d-q\|^2/\gamma .
 \label{eq:descent}
\end{align}
The vector $z$ has mean zero, so
$\|d\|^2=\E_{T_t}(z)\ge\beta\|z\|^2$. Each of the $n-1$ edges
contributes at most $u^2/4$ to the squared rounding error.
Dividing by $n$ yields
\[
  e_{t+1}^2\le (1-\gamma\beta)e_t^2+\frac{n-1}{4n\gamma}u^2 .
\]
Summing the geometric progression gives the stated estimate.

\emph{Why the transfers stop.}
Return to the first line of~\eqref{eq:descent}. For every nonzero
$q_i$ the strict bound above gives $2d_iq_i>q_i^2/\gamma$.
Thus the squared norm decreases strictly in any step with a
nonzero transfer. The uncentred sum $\sum_v x_v(t)^2$ differs
from this norm squared by the fixed amount $n\bar x^2$. It is a
nonnegative integer multiple of $u^2$, so each strict decrease
costs at least $u^2$. The initial sum is at most $nA^2$. Hence
at most $nA^2/u^2$ steps have a nonzero transfer.
\end{proof}

We can take $\beta=\Lambda$ from Theorem~\ref{th:core} or $b$
from Theorem~\ref{th:approx}. The count of steps with nonzero
transfers allows arbitrarily long waits. For instance, a schedule
can repeat a tree on which every transfer vanishes before it
first uses an edge with a larger difference. The count gives
no common deadline for the last transfer.

\paragraph{Sharp order on one long path.}
Take a core edge $ab$ and join its endpoints by a path of length
$2s$, with $s\ge2$. Every feasible tree is a path on $2s+1$
vertices, so $\gap=\Theta(s^{-2})$. Choose $\gamma=2^{-k}$ for
an integer $k\ge2$ and take $A\ge su/(2\gamma)$. At position
$i=0,\ldots,2s$ along the added path put the grid value
\[
                    \frac{u}{2\gamma}\min(i,2s-i).
\]
The end values agree. On each edge of the added path the proposed
transfer has magnitude exactly $u/2$ and rounds to zero. The
values never change, even if we use every tree.

On the first $s+1$ vertices alone the least sum of squared
deviations is $s(s+1)(s+2)(u/(2\gamma))^2/12$. Divide by $2s+1$
and take the square root. Together with the range of the values
this gives a persistent error of order $su/\gamma$, or
$u/(\gamma\sqrt{\gap})$. Thus for rule~\eqref{rule} the dependence
on the gap in the limiting bound with $\beta=\gap$ is sharp in order.

\section{Which errors can remain?}\label{sec:final}

In the left tree of Figure~\ref{fig:split}, the vertices $x$ and
$y$ are the ends of a path. Small differences along that path
can add up to a large difference between them. In the other tree
they are neighbours. If we alternate the trees, a state that
persists must give zero transfer on $xy$ as well as on the four
edges of the first tree.

Call an edge \emph{recurrent} if the schedule uses it infinitely
often. Let $R$ be the graph on the original vertex set consisting
of the recurrent edges. Some tree in the finite family occurs
infinitely often, so $R$ is connected. Call a vector \emph{frozen}
on a graph if every edge of that graph gives zero transfer.
By~\eqref{rule}, a grid difference gives zero transfer precisely
when its magnitude is at most $u/(2\gamma)$, including equality.
Thus with $K=\lfloor1/(2\gamma)\rfloor$ the largest such grid
difference is $Ku$.

How large can the variance be under these edge constraints?
Measuring values in units of $Ku$ reduces the question to functions
that change by at most one on every edge. Such a function is called
\emph{1-Lipschitz}, since its difference between any two vertices
is bounded by their graph distance. The \emph{spread} of $R$ is
\[
       \spread(R)=\max_{f\ \mathrm{1\text{-}Lipschitz}}
                       \frac{\V_R(f)}{n}.
\]
We may set one value to zero by translation. All other values then
have magnitude at most the diameter, so the maximum is attained
on a compact set. Alon, Boppana and Spencer introduced spread and
proved that an integer-valued maximizer exists
\cite[Theorem~2.1]{spread}. We give the short rounding argument
because it lets us realize a maximizer on the prescribed grid.

By Theorem~\ref{th:round} the vector eventually stops changing.
Denote its final root-mean-square error by $e_\infty$.

\begin{theorem}\label{th:stationary}
For every schedule and every initial vector,
\[
                      e_\infty^2\le (Ku)^2\spread(R).
\]
For any fixed schedule in which every used edge recurs infinitely
often, equality is attained by some initial data if
$A\ge Ku\,\operatorname{diam}(R)$.
\end{theorem}
\begin{proof}
Once transfers have stopped, the vector is frozen on $R$.
Otherwise some edge in $R$ would carry a nonzero transfer at its
next use. Dividing the final vector by $Ku$ therefore gives a
1-Lipschitz function. Its mean is $\bar x/(Ku)$ by conservation,
so its variance is $e_\infty^2/(Ku)^2$. This proves the bound.

For equality, take a maximizing $f$ with one value zero. Draw a
single uniform $U\in[0,1)$ and put $g_v=\lfloor f_v+U\rfloor$
at every vertex. Using the same $U$ preserves differences of at
most one along edges, and $\mathbb E g=f$. The function $\V_R$
is convex, being the squared norm after orthogonal projection
off the constants. Hence $\mathbb E\V_R(g)\ge\V_R(f)$, and some
integer-valued $g$ attains the maximum.

The chosen zero stays zero, so $|g_v|\le\operatorname{diam}(R)$.
Under the range assumption $Ku g$ is an admissible initial vector.
Every edge ever used by the fixed schedule belongs to $R$. Thus
$Ku g$ is frozen from the first step and its error attains the bound.
\end{proof}

\paragraph{The five-vertex example.}
For the path in Figure~\ref{fig:split} the identity
$n\V_R(f)=\sum_{i<j}(f_i-f_j)^2$ shows that distance from one end
is optimal. It maximizes every pairwise difference in absolute
value. The variance of $0,1,2,3,4$ is $2$.

For the cycle we may take an integer maximizer. Its range is at
most the diameter, two. Range at most one gives variance at most
$1/4$. For range two, shift the minimum to zero. Each of the two
arcs from a minimum to a maximum must contain a vertex of value
one. Thus either two or three vertices take values in $\{0,2\}$.
With two the variance is $2/5$. With three the multiplicities of
$0,1,2$ are $1,2,2$ or $2,2,1$, giving $14/25$ in either case.

Take $u=1$, $\gamma=1/4$ and $A=4$, so $Ku=2$.
In the order $a,x,y,z,b$, Figure~\ref{fig:frozen} gives the vectors
$(2,4,-4,-2,0)$ and $(0,2,4,4,2)$. They attain the two upper
bounds already at this input range. The first vector can persist
only while $xy$ stays absent.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
 val/.style={circle,draw=ink,fill=white,minimum size=6.2mm,inner sep=.6pt},
 tag/.style={text=ink,font=\small}]
\foreach \shift/\av/\xv/\yv/\zv/\bv in {0/2/4/-4/-2/0,6.65/0/2/4/4/2}{
 \begin{scope}[xshift=\shift cm]
 \draw[ink,very thick] (0,0)--(4,0);
 \draw[sea,very thick] (0,0)--(.45,1.15) (2,1.15)--(3.55,1.15)--(4,0);
 \ifdim\shift pt=0pt
   \draw[rust,dashed,thick] (.45,1.15)--(2,1.15);
   \node at (2,-.94) {One tree, $e_\infty^2=8$};
 \else
   \draw[sea,very thick] (.45,1.15)--(2,1.15);
   \node at (2,-.94) {Alternating trees, $e_\infty^2=56/25$};
 \fi
 \node[val,label=below:{$a$}] at (0,0) {$\av$};
 \node[val,label=below:{$b$}] at (4,0) {$\bv$};
 \node[val,label=above:{$x$}] at (.45,1.15) {$\xv$};
 \node[val,label=above:{$y$}] at (2,1.15) {$\yv$};
 \node[val,label=above:{$z$}] at (3.55,1.15) {$\zv$};
 \end{scope}
}
\end{tikzpicture}
\caption{Two initial states that attain the worst final mean squared
errors for $u=1$, $\gamma=1/4$ and $A=4$. All solid edges have
differences at most two, so no transfer occurs. On the left $xy$
is always absent and its endpoints differ by eight. On the right
we show the union of the two alternating trees. Only four of its
five edges are active at a time.}
\label{fig:frozen}
\end{figure}

\needspace{11\baselineskip}
\subsection{A linear improvement at bounded degree}

In the example, switching completes a cycle. To get a larger
improvement we want the core to be a long path but the recurrent
edges to keep the variance bounded for every 1-Lipschitz function.
We can arrange this with only three added paths at each core
vertex. In what follows the \emph{full graph} consists of the core
and the added paths before any breaks.

\begin{corollary}\label{cor:expander}
There are families with maximum degree five in the full graph and
gap $\Theta(n^{-2})$ for every tree. Take $A\ge nKu$. Repeating
any one tree gives worst final root-mean-square error $\Theta(nKu)$.
Any fixed schedule in which all trees recur gives worst final
root-mean-square error $\Theta(Ku)$.
\end{corollary}
\begin{proof}
Use a path on $h$ vertices as core. On the same vertices choose a
connected simple cubic graph $X$ with $\spread(X)\le C$ for an
absolute constant $C$. Such graphs exist for arbitrarily large $h$
by the bounded-spread theorem for random regular graphs of
Addario-Berry, Janson and McDiarmid~\cite{randomspread}, applied
with degree three.

For each edge of $X$ add a path of length four between its endpoints.
The edge of $X$ only specifies the endpoints. Even when these are
neighbours on the core path, we add no second copy of the core edge.
There are $3h/2$ new paths with three internal vertices each, so
$n=h+9h/2$. An interior core vertex has its two original neighbours
and three additional neighbours, giving maximum degree five.

\emph{One tree.}
Label the core $1,\ldots,h$ in path order and extend the labels
constantly along the branches. The energy is $h-1$. The core alone
contributes at least $h(h^2-1)/12$ to the sum of squared deviations.
This gives an upper bound $O(n^{-2})$ on the gap. The same labels
are 1-Lipschitz, so they give a lower bound $\Omega(n^2)$ on the
spread. Conversely, summing differences along a path between
extreme values and applying Cauchy--Schwarz bounds the squared
range by $(n-1)$ times the energy. The sum of squared deviations
is at most $n$ times the squared range, giving the reverse gap
bound. The diameter bound on the range of a 1-Lipschitz function
gives the reverse spread bound.

\emph{All trees recurrent.}
Now $R$ contains every added path in full. Restrict a 1-Lipschitz
function $f$ on $R$ to the core, writing $y$ for the restriction
and $m$ for its mean. The endpoints of an edge of $X$ differ by
at most four in $y$. Thus $y/4$ is 1-Lipschitz on $X$ and
\[
           \sum_i(y_i-m)^2\le 16h\spread(X)\le16Ch .
\]
Assign each internal vertex of an added path to either endpoint.
A core vertex receives at most nine assignments. An assigned
vertex $v$ lies within three edges of its endpoint $i$, whence
$(f_v-m)^2\le 18+2(y_i-m)^2$. Using $m$ as a trial centre and
summing over the core and the $9h/2$ new vertices gives
\[
 \V_R(f)\le\sum_v(f_v-m)^2\le81h+19\sum_i(y_i-m)^2=O(h).
\]
After division by $n$ we get $\spread(R)=O(1)$. Giving
$\lfloor n/2\rfloor$ vertices value zero and the rest value one
gives a constant lower bound. Since every diameter is less than
$n$, Theorem~\ref{th:stationary} gives equality in the worst case
for both types of fixed schedule. Taking square roots proves the
two error estimates.
\end{proof}

It suffices that both breaks on each path recur. We can arrange this without visiting every tree.

\subsection{A short schedule and a bound on the stopping time}
\label{sec:short}

Let $R_{\rm all}$ be the union of all feasible trees. If
$A\ge Ku\operatorname{diam}(R_{\rm all})$, the construction in
Theorem~\ref{th:stationary} gives an input frozen on $R_{\rm all}$
with mean squared error $(Ku)^2\spread(R_{\rm all})$. No schedule
can reduce this error, even by observing the current values.

To attain this worst-case bound, start at any supplied tree.
Call a path \emph{movable} if it admits at least two breaks.
Move the break on each movable path in turn, undo the changes
in reverse order and repeat. If none is movable, keep the initial
tree. At most one split changes per step.

Every edge omitted at one break of a movable path is present at
the other. A path with a unique break contributes just its end
edges. Hence $R=R_{\rm all}$ and Theorem~\ref{th:stationary} gives
the matching upper bound. The period is at most $2J$, even for
the $2^J$ trees of Corollary~\ref{cor:expander}.

\paragraph{Time to the final state.}
A period without transfers leaves the state fixed forever. To
bound the elapsed time, take $0<\beta\le\gap$ and put
\[
  t_0=\left\lceil\frac{\log(1+A^2/u^2)}{\gamma\beta}\right\rceil .
\]
Since $e_0^2\le A^2$ and $1-\gamma\beta\le\exp(-\gamma\beta)$,
Theorem~\ref{th:round} gives
$ne_{t_0}^2\le nu^2(1+1/(4\gamma^2\beta))$.
Each subsequent period with a transfer decreases this sum by at
least $u^2$. Counting one final period without transfers, at most
\[
     2J\left(1+\left\lfloor n\left(1+\frac{1}{4\gamma^2\beta}\right)
                      \right\rfloor\right)
\]
more steps suffice. For fixed $\gamma,\beta$ only $t_0$ depends
on the input range, and it does so logarithmically.

\paragraph{Open questions.}
Can a polynomial-time algorithm achieve an approximation factor
strictly below two? Does a polynomial-time approximation scheme
exist for diameter six? For rounded transfers, how much can we
shorten the time to stabilization by choosing each tree in response
to the current values, if only one break can move per step?

%% file: switches.tex
\section{Realizing the switches with moving blockers}\label{sec:motion}

The schedule in Section~\ref{sec:short} changes at most one split
at a time. Can we still make each prescribed change if some edges
outside the tree are temporarily unavailable? The
attached paths, the argument protecting their interiors and the
ordering used below come from the unpublished manuscript
\cite{protected}. We give the details here to specify exactly
which motions the argument permits. Gupta, Kumar and
Pai~\cite{gupta2022} study the related distributed problem of
changing one prescribed spanning tree into another.

\paragraph{The motion rule.}
Allow extra edges between core vertices, all outside the active
tree. Start with a supplied tree in $\calF$ and put labelled
\emph{blockers} on distinct extra edges. A blocker prevents the
edge it occupies from being inserted. Think of each vertex as a
processor. One \emph{epoch} consists of the following operations.
\begin{enumerate}
\item All blockers move simultaneously. Each must move to a
different edge outside the current tree sharing an endpoint with
its old edge. Their destinations must be distinct. Two blockers
may swap edges.
\item The processors average on the current tree. They may then
keep it or change one split, inserting the unoccupied edge at
the old break and deleting the tree edge at the new break
(Figure~\ref{fig:protected-ear}).
\end{enumerate}
Assume that a legal first motion exists. To check this, list the
legal destinations of each blocker and test whether the blockers
can be matched to distinct destinations.

\input{path}

\begin{proposition}\label{prop:tour}
From the supplied start, the processors can continue indefinitely
against every sequence of legal blocker motions. They can use every tree with limiting
frequency $1/|\calF|$. Alternatively a periodic schedule with at
most $2J$ epochs per period can make every edge that belongs to
some tree recur.
\end{proposition}
\begin{proof}
The interior edges of an added path are those between its internal
vertices. The only edges outside this set that meet an interior
edge are the two end edges of the path. Both always belong to the
active tree. Starting on extra core edges, the blockers therefore
remain on extra core edges. In particular every omitted interior
edge is available to the processors. The previous blocker positions
also remain outside the new tree. Reversing the last motion gives
a legal next motion, so play can continue indefinitely.

For equal frequencies, list the tuples of splits so that consecutive
tuples differ in just one coordinate. For a single path use
increasing order of the first length. For several paths, form one
block for each first-coordinate value in increasing order. Within
successive blocks read the list for the remaining coordinates
alternately forwards and backwards. This \emph{reflected order}
makes the last suffix in one block the first suffix in the next.
Only the first coordinate changes at a block boundary.

From the supplied tuple, follow the list to the end. Hold there
for one more epoch, return along the reversed list, hold once at
the first tuple and repeat. After the initial segment, each tuple
appears twice in $2|\calF|$ epochs, including the two endpoints.
If the list has just one tuple, always keep it.

For recurrence alone, follow the schedule in Section~\ref{sec:short}.
Every required exchange is available, so the same period bound
holds in epochs.
\end{proof}

\paragraph{Implementation.}
Assume reliable synchronous messages. Over the starting tree a
designated root can collect the graph, the path orders, the initial
tree and a witness to a legal first motion. Routing and broadcasting
$B$ bits of tagged records costs $O(nB)$ transmitted bits, since
each record traverses at most $n-1$ edges in either operation.
The root stores the description separately.

The root need not store the full list of trees. Call the position
of a tuple in the list its rank, starting at zero. To decode a rank, divide it by the number of suffix
tuples. The quotient is the block index. In an even block use the
remainder as the suffix rank. In an odd block subtract the
remainder from the largest suffix rank. Recurse on the suffix.
Reversing these operations gives the rank of the supplied start.
A rank takes $O(1+\log|\calF|)$ bits and decoding takes polynomial
local work.

For a $w$-bit command including edge identifiers, the root broadcasts
the command, collects readiness flags and makes a final broadcast.
These passes cost $O(nw)$ bits before padding. If the rooted tree
has depth at most $D_0$ and each directed edge carries $\mu$ bits
per slot, the passes take $O(D_0(1+\lceil w/\mu\rceil))$ slots.
During the first broadcast each processor other than the root can
record the neighbour from which it receives the command as its parent.

For grid unit $u=2^{-b}$ and gain $\gamma=2^{-k}$, with $b,k$
nonnegative integers, each value is represented by its signed
grid index. Since its magnitude is at most $A/u$, the index takes
$w_d=O(1+b+\log(1+A))$ bits. Sending an index in both directions
on each tree edge costs $2(n-1)w_d$ bits per step before padding.
Subtract the indices and divide by $2^k$, rounding to the nearest
integer with ties towards zero. Beyond the input buffers an
accumulator of $O(w_d+k+\log(1+\Delta))$ bits suffices.
The communication bounds exclude local computation. With equal
epoch durations, including any padding, the equal frequencies
on the full tour also give equal time shares.

%% file: path.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[every node/.style={font=\small},v/.style={circle,draw,fill=white,inner sep=3pt}]
\node[v] (a) at (0,0) {$a$};\node[v] (b) at (6,0) {$b$};
\node[v] (c) at (2,-1.5) {$c$};\node[v] (d) at (4,-1.5) {$d$};
\node[v] (x) at (0,2) {$x$};\node[v] (y) at (3,2) {$y$};\node[v] (z) at (6,2) {$z$};
\draw[very thick] (a)--(b) (a)--(c) (a)--(d) (a)--(x) (z)--(b);
\draw[dashed,thick,rust] (x)--node[above] {omitted}(y);
\draw[double,thick,sea] (y)--node[above] {$yz$}(z);
\draw[densely dotted,thick] (b) .. controls (6,-2.8) and (2,-2.8) .. (c);
\node[fill=white,inner sep=1pt] at (4,-2.5) {1};
\draw[densely dotted,thick] (b)--node[pos=.54,above left,inner sep=1pt] {2}(d);
\node[align=left,anchor=west] at (7,.5) {Fixed edges (thick)\\Active interior (double)\\Omitted edge (dashed)\\Blocker positions (dotted)};
\end{tikzpicture}
\caption{The core is a star centred at $a$. On the added path
$a,x,y,z,b$, only the fixed edges $ax$ and $zb$ meet an interior
edge from outside $\{xy,yz\}$. Blockers 1 and 2 can swap $bc$ and
$bd$ at every epoch since the edges meet at $b$. The processors
can insert $xy$ and remove $yz$ regardless of the swap.}
\label{fig:protected-ear}
\end{figure}

%% file: references.bib
@inproceedings{gupta2022,
  author = {Siddharth Gupta and Manish Kumar and Shreyas Pai},
  title = {Brief Announcement: Distributed Reconfiguration of Spanning Trees},
  booktitle = {Stabilization, Safety, and Security of Distributed Systems},
  series = {Lecture Notes in Computer Science},
  volume = {13751}, pages = {346--351}, year = {2022},
  doi = {10.1007/978-3-031-21017-4_25},
  eprint = {2211.01725}, archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2211.01725v1}
}

@article{load,author={Tobias Friedrich and Martin Gairing and Thomas Sauerwald},
 title={Quasirandom Load Balancing},journal={SIAM Journal on Computing},volume={41},
 number={4},pages={747--771},year={2012},doi={10.1137/100799216}}

@article{nedic2009,
  author = {Angelia Nedi{\'c} and Alex Olshevsky and Asuman Ozdaglar and John N. Tsitsiklis},
  title = {On Distributed Averaging Algorithms and Quantization Effects},
  journal = {IEEE Transactions on Automatic Control},
  volume = {54}, number = {11}, pages = {2506--2517}, year = {2009},
  doi = {10.1109/TAC.2009.2031203},
  url = {https://www.mit.edu/~jnt/Papers/J123-09-quant-averaging.pdf}
}

@misc{protected,
 key={Uniform visits}, title={Uniform Visits to Protected Spanning Trees under Moving Edge Blockers},
 year={2026}, note={Unpublished manuscript. See the boundary protection and attached path constructions}}

@article{patra,
 author={K. L. Patra and A. K. Lal},
 title={The effect on the algebraic connectivity of a tree by grafting or collapsing of edges},
 journal={Linear Algebra and its Applications}, volume={428}, number={4},
 pages={855--864}, year={2008}, doi={10.1016/j.laa.2007.08.018}}

@article{pade,
 author={Hannes Gernandt and Jan Philipp Pade},
 title={Schur reduction of trees and extremal entries of the {Fiedler} vector},
 journal={Linear Algebra and its Applications}, volume={570}, pages={93--122},
 year={2019}, doi={10.1016/j.laa.2019.02.008}}

@article{mosk,
 author={Damon Mosk-Aoyama},
 title={Maximum algebraic connectivity augmentation is {NP}-hard},
 journal={Operations Research Letters}, volume={36}, number={6},
 pages={677--679}, year={2008}, doi={10.1016/j.orl.2008.09.001}}

@article{kelk,
 author={Steven Kelk and Fabio Pardi and Celine Scornavacca and Leo van Iersel},
 title={Finding a most parsimonious or likely tree in a network with respect to an alignment},
 journal={Journal of Mathematical Biology}, volume={78}, number={1}, pages={527--547},
 year={2019}, doi={10.1007/s00285-018-1282-2}}

@incollection{algebraic,
 author={Ioannis Z. Emiris and Bernard Mourrain and Elias P. Tsigaridas},
 title={Real algebraic numbers: Complexity analysis and experimentation},
 booktitle={Reliable Implementation of Real Number Algorithms: Theory and Practice},
 series={Lecture Notes in Computer Science}, volume={5045}, pages={57--82},
 publisher={Springer}, year={2008},
 doi={10.1007/978-3-540-85521-7_4}}

@article{spread,
 author={Noga Alon and Ravi Boppana and Joel Spencer},
 title={An asymptotic isoperimetric inequality},
 journal={Geometric and Functional Analysis}, volume={8}, number={3}, pages={411--436}, year={1998},
 doi={10.1007/s000390050062}}

@article{guo,
 author={Meng Guo and Dimos V. Dimarogonas},
 title={Consensus with quantized relative state measurements},
 journal={Automatica}, volume={49}, number={8}, pages={2531--2537}, year={2013},
 doi={10.1016/j.automatica.2013.05.001}}

@inproceedings{sun,
 author={Yueheng Sun and Shuo Zhang and Xingmao Ruan},
 title={Community Detection of Complex Networks Based on the Spectrum Optimization Algorithm},
 booktitle={Proceedings of the 2nd International Conference on Software Engineering,
 Knowledge Engineering and Information Engineering},
 publisher={Atlantis Press}, pages={188--191}, year={2014},
 doi={10.2991/sekeie-14.2014.44}}

@article{fallat,
 author={Shaun Fallat and Steve Kirkland},
 title={Extremizing algebraic connectivity subject to graph theoretic constraints},
 journal={Electronic Journal of Linear Algebra}, volume={3},
 pages={48--74}, year={1998}, doi={10.13001/1081-3810.1014}}

@article{degrees,
 author={T{\"u}rker B{\i}y{\i}ko{\u{g}}lu and Josef Leydold},
 title={Algebraic connectivity and degree sequences of trees},
 journal={Linear Algebra and its Applications}, volume={430}, number={2--3},
 pages={811--817}, year={2009}, doi={10.1016/j.laa.2008.09.030}}

@article{cubic,
 author={Paola Alimonti and Viggo Kann},
 title={Some {APX}-completeness results for cubic graphs},
 journal={Theoretical Computer Science}, volume={237}, number={1--2},
 pages={123--134}, year={2000}, doi={10.1016/S0304-3975(98)00158-3}}

@misc{mcquillan,
 author={Colin McQuillan},
 title={Answer to \emph{{A}n edge partitioning problem on cubic graphs}},
 howpublished={\href{https://cstheory.stackexchange.com/questions/2307/an-edge-partitioning-problem-on-cubic-graphs}{Theoretical Computer Science Stack Exchange}, question 2307},
 month={25 October}, year={2010}}

@article{kashyap,
 author={Akshay Kashyap and Tamer Ba{\c{s}}ar and R. Srikant},
 title={Quantized consensus}, journal={Automatica},
 volume={43}, number={7}, pages={1192--1203}, year={2007},
 doi={10.1016/j.automatica.2007.01.002}}

@article{randomspread,
 author={Louigi Addario-Berry and Svante Janson and Colin {McDiarmid}},
 title={On the spread of random graphs},
 journal={Combinatorics, Probability and Computing}, volume={23},
 number={4}, pages={477--504}, year={2014}, doi={10.1017/S0963548314000248},
 note={See also \href{https://arxiv.org/abs/0902.1156}{arXiv:0902.1156}, Theorem~1.2}}
